\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Branching degrees in the Gilbert--Steiner problem},
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdfsubject={Mathematics},
  pdfkeywords={Gilbert--Steiner problem, branched optimal transport, branching degree, spherical caps, random vectors}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Gilbert--Steiner branching degrees]{Branching degrees in the Gilbert--Steiner problem}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother
\date{}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}
\begin{document}
\begin{abstract}
Cherkashin asked how large the degree of a Gilbert--Steiner branching point can be in $\R^d$ for fixed $1/2<p<1$ and cost $m^p$.
We prove that the maximum is of order $d^{1/(2(1-p))}\log d$, with constants depending only on $p$, even for single-source stars.
For such stars with equal sink masses, the maximum number $N$ of sinks satisfies $N^{2(1-p)}-1\sim (1-p)d$ whenever $d\to\infty$ and $p\to1$ from below.
\end{abstract}
\maketitle
\section{Introduction}
In Gilbert's network problem \cite{Gilbert}, sharing an edge reduces the cost of carrying two loads in the same direction. How many edges can meet at a free junction? In the plane every genuine junction is trivalent \cite{CP}. In higher dimensions Cherkashin \cite{C} identified the threshold $p=1/2$ for the failure of trivalence and constructed examples of degree $d+1$ above the threshold. For fixed $p>1/2$, pairwise angles give an exponential upper bound. Cherkashin asked for better estimates in Question~1.2 of Teplitskaya's collection \cite{T}. We determine the order and identify the contribution of the different edge masses.

\subsection{Networks and degrees}
We work with the finite graph formulation of \cite{T}. Prescribe a finitely supported signed measure of total mass zero in $\R^d$, with negative atoms at sources and positive atoms at sinks. A flow consists of a finite simple graph on points of $\R^d$ and positive masses $m_{xy}$ on its oriented edges, with
\[
 \sum_{x\to y}m_{xy}(\delta_y-\delta_x)
   =\text{prescribed measure}.
\]
An optimal flow minimizes $\sum_{x\to y}m_{xy}^p\norm{x-y}$ over all such graphs and flows. A branching point is a nonterminal vertex of degree at least three. A single-source star has one edge from the source to the branching point and one from there to each sink.

Write $B,B_1,S$ for the maximum degrees, respectively, of a branching point in any optimal flow, of the center of an optimal single-source star, and of the source in any optimal single-source flow. All depend on $(d,p)$. Put
\[
 a=1-p,\qquad D=d^{1/(2a)}.
\]
For a refined count, restrict the masses of the edges \emph{leaving the vertex being counted} to at most $H$ distinct values with largest-to-smallest ratio at most $R$. Write $B_1(H,R)$ and $S(H,R)$ for these restricted maxima, suppressing $d,p$. Allow $H=\infty$ or $R=\infty$ to remove a restriction. Let $N=B_1(1,1)-1$.

\begin{theorem}\label{fixed}
Fix $1/2<p<1$. As $d\to\infty$,
\[
 B\asymp_p B_1\asymp_p S\asymp_p D\log d.
\]
Uniformly for integers $H\ge1$ and real $R\ge1$, including unrestricted parameters,
\[
 B_1(H,R)-1\asymp_p S(H,R)
 \asymp_p D\min\{H,1+\log R,\log d\}.
\]
\end{theorem}

\begin{theorem}\label{joint}
Along every sequence $d\to\infty$, $a=1-p\to0^+$,
\[
 \frac{N(d,p)^{2a}-1}{ad}\longrightarrow 1.
\]
In particular, if $ad\to c\in[0,\infty)$, then
\[
 \frac{\log N(d,p)}d\longrightarrow
 \begin{cases}\log(1+c)/(2c)&c>0,\\1/2&c=0.\end{cases}
\]
Moreover $\sup_{1/2<p<1}N(d,p)$ is finite for each $d\ge2$ and equals $\exp((1/2+o(1))d)$ as $d\to\infty$.
\end{theorem}

Thus any bound on $B$ depending only on the dimension must be at least $\exp((1/2-o(1))d)$. Its finiteness for unrestricted masses remains open in this work. In particular, our upper estimate in Theorem~\ref{joint} uses equality in the balance equation at a free junction.

The fixed-exponent upper bound groups well-separated mass scales and tests their Gram matrices with a quadratic polynomial. For the lower bound we prescribe the axial contribution of each scale by an increment of $x^p$. This makes every complete tail of scales an equality case. The resulting deficit for partial scales pays for the transverse components. In the equal-mass problem, averaging over caps gives the upper bound with its leading constant. The matching construction uses different estimates for small, intermediate and large subsets.

\section{Local tests and counting edges}
Let $e_i$ point from a vertex towards its neighbors, with $\norm{e_i}=1$, and let $b_i$ be the signed outward flows. For every subset $I$ of incident edges,
\begin{equation}\label{split}
 \norm{\sum_{i\in I}|b_i|^p e_i}\le \left|\sum_{i\in I}b_i\right|^p .
\end{equation}
Indeed, move the ends indexed by $I$ from the vertex to a new point at displacement $tu$, $\norm u=1$, and connect the two points with signed flow $\sum_I b_i$, omitting a zero connection. This preserves the boundary. For small $t>0$ the new point avoids all old vertices. The right derivative of the cost is $|\sum_I b_i|^p-\ip{u}{\sum_I |b_i|^p e_i}$, which is nonnegative. Maximize over $u$.

For positive masses $m_i$ put $M_I=\sum_{i\in I}m_i$, $V_I=\sum_{i\in I}m_i^p e_i$, and use a subscript $*$ for the full set. We recall the star criterion of Volz et al.\ \cite{V}, also stated in \cite{C,T}.
\begin{lemma}\label{star}
For a star centered at zero with sink directions $e_i$ and source direction $-u$, optimality is equivalent to
\begin{equation}\label{test}
 V_*=M_*^p u,\qquad \norm{V_I}\le M_I^p\quad\text{for every }I.
\end{equation}
With the source at zero only the subset inequalities are needed.
\end{lemma}
\begin{proof}
Necessity follows from \eqref{split}, including the full incident set at a free center. For sufficiency, remove cycles in any competitor by varying a circulation on a simple cycle while preserving edge signs. The cost is concave until an edge vanishes, so one endpoint of the allowed interval has no greater cost. For an unbounded endpoint all cycle edges are oriented consistently and decreasing all their masses works. Iterate. Every nontrivial component of the forest must contain the unique source, since its boundary sums to zero and a leaf has nonzero boundary. Cutting an edge now shows that it carries $M_I$ away from the source, where $I$ consists of the downstream sinks. If $x_i$ are the sinks and $z$ the source, summing along paths gives
\[
 \sum_i m_i^p\ip{e_i}{x_i-z}
 =\sum_{x\to y}\ip{V_{I(x,y)}}{y-x}
 \le\sum_{x\to y} M_{I(x,y)}^p\norm{y-x}.
\]
The left side equals the star cost by balance, or directly if $z=0$.
\end{proof}

\begin{proposition}\label{upper}
Set $L=1+\lceil a^{-1}\log_2(2pd)\rceil$ and
$C=2^{2p+1}(2p+1)/(2p-1)$. Every vertex has degree at most $L(Cd)^{1/(2a)}$. For outgoing edges subject to the restrictions above one can replace $L$ by $\min\{L,H,1+\lceil\log_2 R\rceil\}$.
\end{proposition}
\begin{proof}
For opposite signs \eqref{split} gives $\ip{e_i}{e_j}<0$. For equal signs and $t=|b_j/b_i|\le1$ it gives
\[
 2t^p\ip{e_i}{e_j}\le (1+t)^{2p}-1-t^{2p}<2pt.
\]
The last inequality follows by integration from $(1+t)^{2p-1}<1+t^{2p-1}$.

Split each shell $2^{-r-1}<|b_i|\le2^{-r}$ by sign. In a resulting block $T$ of size $k$, the positive projections on any unit vector $v$, in decreasing order, satisfy $x_j\le 2^p j^{-a}$ by applying \eqref{split} to the first $j$. Applying this also to $-v$, we obtain for $G_T=\sum_T e_i e_i^\top$
\[
 \norm{G_T}_{\rm op}\le 2^{2p+1}\sum_{j=1}^k j^{-2a}
 \le \frac{2^{2p+1}}{2p-1}k^{2p-1}.
\]
Also $\norm{\sum_T e_i}\le 2^p k^p$ by retaining the positive projections along the sum and applying \eqref{split} to them, using the lower mass cutoff.

Collect all blocks with $r$ in one residue class modulo $L$ into $A$. Across different blocks in $A$ the inner product is at most $\eps=1/(2d)$, since for distinct shells $t\le2^{1-L}$. Use $F(x)=(x-\eps)(x+1)$. For $G_A=\sum_A e_i e_i^\top$ we have $\operatorname{tr}(G_A^2)\ge |A|^2/d$, and hence
\begin{align*}
 \frac{|A|^2}{2d}
 &\le \sum_{i,j\in A}F(\ip{e_i}{e_j})\\
 &\le\sum_{T\subset A}\left(\operatorname{tr}(G_T^2)+\norm{\sum_T e_i}^2\right)
 \le (C/2)\sum_{T\subset A}|T|^{2p}\le(C/2)|A|^{2p}.
\end{align*}
Here the linear term in the first sum is nonnegative, cross-block terms are nonpositive, and $\operatorname{tr}(G_T^2)\le k\norm{G_T}_{\rm op}$. Summing the resulting bound over occupied classes proves both claims, since the restricted masses occupy at most $1+\lceil\log_2 R\rceil$ shells and at most $H$ shells.
\end{proof}

\section{A construction on several mass scales}
Throughout this section $p$ is fixed. Write $q=d-1$, take a unit vector $u$ and work transversely in $u^\perp=\R^q$. For $1\le r\le M$ write
\[
 x_r=2^{-r},\quad T_r=\sum_{j=r}^M x_j,\quad T_{M+1}=0,\quad
 c_r=\frac{T_r^p-T_{r+1}^p}{x_r^p}.
\]
Thus $0<c_r\le1$. Give each of $K$ sinks at level $r$ mass $x_r$, with $K$ even, and use directions
\begin{equation}\label{lat}
 e_{ri}=c_r K^{-a}u+\sqrt{1-c_r^2K^{-2a}}\,w_{ri},
 \qquad \{w_{ri}\}_{i=1}^K=\{\pm v_{rj}:1\le j\le K/2\},
\end{equation}
where $v_{rj}$ are transverse unit vectors. Balance follows by telescoping. For fractions $\phi_r$ of each level selected, set
\[
 \Phi=\sum x_r\phi_r,\qquad P=\sum c_r x_r^p\phi_r,\qquad
 \psi_r=\min(\phi_r,1-\phi_r).
\]
The selected mass is $K\Phi$ and its axial contribution is $K^pP$.

\begin{lemma}\label{gap}
There are $\delta,\kappa>0$ depending only on $p$ such that for all $\phi\in[0,1]^M$,
\[
 \Phi^p-P\ge\delta\sum x_r^p\psi_r,\qquad
 \Phi^{2p}-P^2\ge\kappa\left(\sum x_r\psi_r\right)^{2p}.
\]
\end{lemma}
\begin{proof}
From each interval $[T_{r+1},T_r]$ take its leftmost portion of length $x_r\phi_r$. The integral of the decreasing function $pt^{p-1}$ over the union is at most its integral on $[0,\Phi]$. On each interval the excess over linear interpolation, divided by $x_r^p$, is
\[
 (z+\phi_r)^p-(1-\phi_r)z^p-\phi_r(z+1)^p,\qquad z=T_{r+1}/x_r\in[0,1].
\]
Since $-(t^p)''\ge p(1-p)2^{p-2}$ on $(0,2]$, the excess is at least $p(1-p)2^{p-3}\phi_r(1-\phi_r)$ by subtracting the quadratic with that curvature and using continuity at zero. This gives the first inequality with $\delta=p(1-p)2^{p-4}$.

Suppose $\Phi>0$. Choose $A>2$ with $A^{-a}\le p/2$. On $J=\{r:x_r>A\Phi\}$ put $Y=\sum_J x_r\phi_r$. The contribution to $P$ there is at most $(A\Phi)^{-a}Y$, and on the complement at most $(\Phi-Y)^p$ by the first inequality. Thus
\[
 \Phi^p-P\ge(p/2)\Phi^{-a}Y.
\]
Off $J$, $\sum_{r\notin J}x_r\psi_r\le (A\Phi)^a(\Phi^p-P)/\delta$.
Combining these bounds and using $\sum x_r\psi_r\le\Phi$ gives
\[
 (\sum x_r\psi_r)^{2p}
 \le(2/p+A^a/\delta)\Phi^p(\Phi^p-P).
\]
The zero case is immediate.
\end{proof}

\subsection{Transverse estimates}
We record a probability estimate used also in the last section. For $v$ uniform on the unit sphere in $\R^q$,
\begin{equation}\label{mgf}
 \E e^{\ip{z}{v}}\le e^{\norm z^2/(2q)}.
\end{equation}
Indeed the direction of a standard Gaussian is independent of its length by polar coordinates. Dividing its first coordinate moments by its radial moments gives
$\E v_1^{2j}=(2j-1)!!/[q(q+2)\cdots(q+2j-2)]$ by integration by parts. Expand the exponential and use symmetry. Consequently for a signed sum $Z$ of $s$ independent such vectors,
\begin{equation}\label{chi}
 \PP\{\norm Z^2\ge s\lambda\}
 \le \exp[-q(\lambda-1-\log\lambda)/2],\qquad \lambda\ge1.
\end{equation}
For an independent standard Gaussian $g$, average $\exp(\sqrt{2t}\ip{g}{Z})$ first in $g$ and then in $Z$ to get
$\E e^{t\norm Z^2}\le\E e^{ts\norm g^2/q}=(1-2ts/q)^{-q/2}$ by \eqref{mgf}. Take $t=q(1-1/\lambda)/(2s)$ in Markov's inequality.

For $K\asymp_p q^{1/(2a)}$ and $1\le M=O_p(\log q)$ we may choose all $v_{rj}$ so that distinct underlying vectors have absolute inner products at most $\mu=O_p(\sqrt{\log q/q})$, and every signed sum of $s$ distinct underlying vectors within one level satisfies
\begin{equation}\label{signed}
 \norm Z\le C_0\left(\sqrt{s}+\frac{s}{\sqrt q}\sqrt{\log(eK/s)}\right).
\end{equation}
Indeed draw independently. The first assertion follows with probability tending to one by \eqref{mgf} and a union bound over polynomially many pairs. For the second use \eqref{chi} with $\lambda=8(1+s\log(eK/s)/q)$, for which $\lambda-1-\log\lambda\ge\lambda/2$. There are at most $(eK/s)^s$ choices per level and size, so the total failure probability is at most $MK e^{-2q}$.

\begin{lemma}\label{sum}
Given $\eta>0$, choose $s_0$ sufficiently large and $b>0$ sufficiently small depending only on $p,\eta$. Put $K=2\lfloor bq^{1/(2a)}/2\rfloor$. For signed sums $Z_r$ as in \eqref{signed} of sizes $s_r$ either zero or at least $s_0$,
\[
 \sum x_r^p\norm{Z_r}\le\eta(\sum x_rs_r)^p .
\]
\end{lemma}
\begin{proof}
Write $Y=\sum x_rs_r>0$, omitting zero terms. For the square root term use $x_r\le Y/s_0$ and $s_r\le Y/x_r$ to obtain
\[
 \sum x_r^p\sqrt{s_r}\le \sqrt Y\sum_{x_r\le Y/s_0}x_r^{p-1/2}
 \lesssim_p Y^p s_0^{1/2-p}.
\]
For $\gamma=(1+p)/2$, $s\sqrt{\log(eK/s)}\lesssim_p K^{1-\gamma}s^\gamma$ on $(0,K]$. Split at $x_r=Y/K$. The sum of $x_r^p s_r\sqrt{\log(eK/s_r)}$ is bounded up to a $p$-dependent factor by
\[
 K\sum_{x_r\le Y/K}x_r^p+
 K^{1-\gamma}Y^\gamma\sum_{x_r>Y/K}x_r^{p-\gamma}
 \lesssim_p K^aY^p
\]
by geometric summation. Now $K^a/\sqrt q\le b^a$, proving the claim.
\end{proof}

\subsection{All subset inequalities}
Choose $\alpha>0$ so that $a\alpha<1/2$ and $p\alpha<(2p-1)/(2a)$. Take any $1\le M\le\alpha\log_2 q$. Then
\begin{equation}\label{small}
 (\mu+K^{-2a})2^{aM}=o(1),\qquad
 K^{1-2p}2^{pM}=o(1).
\end{equation}
In a subset $I$, write $k_r=K\phi_r$. After antipodal cancellation the transverse sum on level $r$ uses $s_r\le K\psi_r$ signed vectors. Denote the norm of the full transverse component by $Q$. We need
\begin{equation}\label{goal}
 Q^2\le K^{2p}(\Phi^{2p}-P^2).
\end{equation}

First suppose some $\phi_r>1/2$. Then $\Phi>2^{-M-1}$. By Lemmas~\ref{sum} and \ref{gap} the levels with $s_r\ge s_0$ contribute at most $\eta K^p(\Phi^{2p}-P^2)^{1/2}/\sqrt\kappa$ in norm. For the others Cauchy--Schwarz gives
\[
 \left(\sum_{s_r<s_0}x_r^p s_r\right)^2
 \le \left(s_0\sum x_r^p\right)K\sum x_r^p\psi_r
 \lesssim_p s_0 K(\Phi^p-P).
\]
By \eqref{small} this is at most $o(1)K^{2p}\Phi^p(\Phi^p-P)$ for fixed $s_0$. This proves \eqref{goal} if $\eta<\sqrt\kappa/2$.

Now suppose all $\phi_r\le1/2$. Use induction on $|I|$, singletons giving equality. Set $W=K\Phi$, $c=(p/2)^{1/(2p-1)}$, $\beta=1/(1+c)$. If one mass $m$ exceeds $\beta W$, write $y=(W-m)/m<c$. Distinct directions in \eqref{lat} have inner product at most $\mu+K^{-2a}$, including antipodal partners. The other masses satisfy $\sum_{i\ne i_{\max}}(m_i/m)^p\le 2^{aM}y$ within $I$. By induction and \eqref{small},
\[
 \norm{V_I}^2/m^{2p}\le1+o(1)y+y^{2p}
 \le1+py\le(1+y)^{2p}.
\]

Otherwise split the levels according to $k_r\ge s_0$ or $k_r<s_0$. Let the former carry fraction $\theta$ of $W$. Their axial component is at most $2^{-a}(\theta W)^p$ by applying Lemma~\ref{gap} to twice their fractions, zero elsewhere. Their transverse norm is at most $\eta(\theta W)^p$ by the proof of Lemma~\ref{sum} with $k_r$ in place of $s_r$, since both terms in \eqref{signed} increase up to $K$. On the remaining occupied levels $\sum x_r^p k_r\lesssim_p s_0 W^p$ by summing from the largest occupied mass, which is at most $W$. Their axial component is therefore $o(W^p)$, and their squared transverse norm is at most
\[
 (\beta W)^{2p-1}(1-\theta)W+O_p(\mu s_0^2 W^{2p})
\]
by expanding the square and bounding off-diagonal inner products from above. Thus
\[
 \frac{\norm{V_I}^2}{W^{2p}}
 \le 2^{-2a}\theta^{2p}+\beta^{2p-1}(1-\theta)+2\eta+\eta^2+o(1).
\]
Choose $\eta$ before $s_0,b$ so that also $2\eta+\eta^2<1-\max(2^{-2a},\beta^{2p-1})$. Since $\theta^{2p}\le\theta$, this closes the induction uniformly.

Take $M=\min\{H,1+\lfloor\log_2 R\rfloor,\lfloor\alpha\log_2 q\rfloor\}$, dropping infinite entries. The ratio is $2^{M-1}$ and there are $MK$ distinct sinks at the unit directions constructed above. Lemma~\ref{star} applies with the source at $-u$ or at zero. Together with Proposition~\ref{upper} this proves Theorem~\ref{fixed}.

\section{Equal masses and exponents tending to one}
\subsection{A cap bound without symmetry assumptions}
Normalize the sink masses to one and write $n$ for their number. By \eqref{test}, $\sum e_i=nbu$ with $b=n^{-a}$. Removing one index gives
\[
 nb-\ip{u}{e_i}\le(n-1)^p\le nb-pb .
\]
Thus $z_i=e_i-bu$ have sum zero, mean squared length $1-b^2$, and squared lengths at most $1-b^2+2ab^2$. In particular
\[
 \ell=\frac1n\sum\norm{z_i}\ge
 \frac{1-b^2}{\sqrt{1-b^2+2ab^2}}.
\]

Let $v$ be uniform on the unit sphere of $\R^d$, choose $0<h<1$, and put $\tau=\PP(v_1\ge h)$, $m=\E(v_1\mid v_1\ge h)$. Select $I=\{i:\ip{v}{z_i}\ge h\norm{z_i}\}$. Each index has probability $\tau$ as $b<1$, and
$\E[\ip{v}{z_i}{\bf1}_{i\in I}]=\tau m\norm{z_i}$. Write $X=|I|/n$, $Z=n^{-1}\sum_I z_i$. Expand $\norm{bXu+Z}^2\le b^2 X^{2p}$ and divide by $X$, setting the quotient to zero for the empty set. This gives
\[
 2b\ip{u}{Z}+\norm Z^2/X\le b^2(X^{2p-1}-X).
\]
The division makes the first term linear, so it vanishes in expectation. Since $\E X=\tau$ and $2p-1\in(0,1)$, Cauchy--Schwarz and Jensen's inequality yield
\[
 (\tau m\ell)^2=(\E\ip{v}{Z})^2
 \le \tau\E(\norm Z^2/X)\le b^2\tau^2(\tau^{-2a}-1).
\]
Writing $U=n^{2a}-1$, we conclude that
\begin{equation}\label{cap}
 \frac{U^2}{U+2a}\le\frac{\tau^{-2a}-1}{h^2},
 \qquad U\le 2a+\frac{\tau^{-2a}-1}{h^2}.
\end{equation}
For fixed $d$ take $h=1/2$. The right side is $O_d(a)$ by convexity in $a$ on $[0,1/2]$, giving $\log n=O_d(1)$.

For the joint limit fix $t>0$ and use $h=t/\sqrt d$. The Gaussian representation and the law of large numbers give $\tau\to\PP(G\ge t)$ for a standard normal $G$. Hence
\[
 \limsup\frac{U}{ad}\le \frac{2\log(1/\PP(G\ge t))}{t^2}.
\]
This tends to one as $t\to\infty$, by integrating the normal density on $[t,t+1/t]$ for the lower tail estimate and using the exponential moment for the upper estimate.

\subsection{Reduction to signed sums}
Let $n$ be even. Use \eqref{lat} with one level, $K=n$, normalizing all masses to one. For a selection of size $k$ with $s$ unpaired indices and transverse signed sum $Z_s$, we require
\[
 (1-n^{-2a})\norm{Z_s}^2\le f(k),\qquad
 f(k)=k^{2p}-n^{-2a}k^2.
\]
Here $s\le k\le n-s$. The derivative $2k^{2p-1}(p-(k/n)^{2a})$ changes sign once from positive to negative. Further, $f(n-s)\ge f(s)$ since
$(1-x)^{2p}-x^{2p}+2x-1$ vanishes at $0,1/2$ and has nonpositive second derivative between them. Thus the necessary and sufficient tests are
\begin{equation}\label{lambda}
 \norm{Z_s}^2\le s\lambda_s,\qquad
 \lambda_s=s\frac{(n/s)^{2a}-1}{n^{2a}-1},
 \quad 1\le s\le n/2,
\end{equation}
for every signed choice of $s$ distinct underlying vectors. Necessity follows by taking $k=s$. The cases $s=0,1$ are automatic.

\begin{corollary}\label{cross}
For $d\ge4$, the choice of an orthonormal basis in $u^\perp$ and its negatives gives an optimal star of degree $2d-1$ exactly when
\[
 (d-1)^{2p-1}-1\ge(d-2)(2d-2)^{-2a}.
\]
\end{corollary}
\begin{proof}
Here $n=2(d-1)$ and $\norm{Z_s}^2=s$. The function $s^{2p-1}-1-(s-1)n^{-2a}$ is concave and zero at one. Its nonnegativity on the integer range is equivalent to the stated endpoint test.
\end{proof}

\subsection{Attaining the cap bound}
Let $q=d-1\to\infty$, $a\to0^+$, and fix $0<\eps<1$. Choose $n$ to be the largest even integer at most
\[
 n_0=(1+(1-\eps)aq)^{1/(2a)} .
\]
Then $\log n\le q/2$ and $\log n/\log q\to\infty$. Indeed for $a\le q^{-1/2}$ use monotonicity of $\log(1+cx)/x$ in $x$ with $c=(1-\eps)q$ to bound $\log n_0$ below by its value at $q^{-1/2}$. Otherwise $\log n_0\gtrsim_\eps (\log q)/a$. Rounding costs $O(a n_0^{2a}/n_0)=o(aq)$ in the power $n_0^{2a}$. Write $L_s=\log(n/s)$ and note
\begin{equation}\label{two}
 \lambda_s\ge\frac{2sL_s}{(1-\eps)q},\qquad
 \lambda_s\ge s^{1-2a}\frac{L_s}{\log n}.
\end{equation}
The first follows from $e^x\ge1+x$, the second from concavity of $1-e^{-2ax}$ on $[0,\log n]$.

Draw $n/2$ independent uniform vectors on the sphere of $\R^q$. We prove \eqref{lambda} with probability tending to one.
For each fixed $s\ge2$, $\lambda_s/s\to1$ by \eqref{two} and $\lambda_s\le s$. If the test fails, some two of the signed vectors have inner product exceeding $(\lambda_s-1)/(s-1)\to1$. With probability tending to one all absolute pairwise inner products are bounded by a fixed $r<1$ sufficiently close to one. Indeed the coordinate density is proportional to $(1-x^2)^{(q-3)/2}$ on $[-1,1]$ by spherical slicing, with normalizing constant $O(\sqrt q)$ by integration over $|x|\le q^{-1/2}$. The union bound costs at most $O(n^2\sqrt q)(1-r^2)^{(q-3)/2}=o(1)$ for $1-r^2<e^{-3}$. This covers any fixed finite range.

Choose $A$ large enough that $\lambda-1-\log\lambda\ge(1-\eps/2)\lambda$ for $\lambda\ge A$. For $s_0\le s\le q^2$, the second inequality in \eqref{two} gives $\lambda_s\ge \sqrt s/2$ eventually, so choose fixed $s_0\ge4A^2$. For $q^2<s\le n/2$, the first inequality gives $\lambda_s\ge 2q\log 2$. Hence for $s\ge s_0$ the probability of any failure at size $s$ is bounded by \eqref{chi} and the count $\binom{n/2}{s}2^s\le(en/s)^s$ by
\[
 \exp\left\{s(1+L_s)-\frac{1-\eps/2}{1-\eps}sL_s\right\}.
\]
For $L_s\ge L_0$ with $L_0$ a sufficiently large fixed constant depending on $\eps$, this is at most $e^{-c_\eps s L_s}$ for some $c_\eps>0$. The sum tends to zero by domination by a geometric series and convergence for each fixed $s$.

It remains to handle $\log 2\le L_s\le L_0$. Here the extra factor $e^s$ in the count would spoil the constant. We isolate the uniform empirical estimate used for this range.

\begin{lemma}[Uniform empirical positive-part estimate]\label{empirical}
Let $q\to\infty$ and let $n$ be even, with $\log n/\log q\to\infty$. Choose $n/2$ independent vectors uniformly on the unit sphere of $\R^q$, and let $(w_i)_{i=1}^n$ be the resulting antipodal family. For a unit vector $v$ put $Y_i=\sqrt q\ip{v}{w_i}$ and write $x_+=\max(x,0)$. For each fixed $B>0$ and $\xi>0$, with probability tending to one,
\begin{equation}\label{emp}
 \frac1n\sum_i(Y_i-b)_+\le \E(Y_1-b)_++\xi
 \qquad(\norm v=1,\ |b|\le B).
\end{equation}
\end{lemma}
\begin{proof}
The averages within the $n/2$ independent pairs lie in $[0,\sqrt q+B]$. For fixed $v,b$ the probability of excess $\xi/2$ is at most $\exp(-c_{\xi,B} n/q)$ by the bounded variable exponential inequality. For completeness, a variable in $[0,R]$ has centered log moment generating function at most $t^2R^2/8$, since its second derivative is a variance under exponential weighting, bounded by $R^2/4$ by comparison with the midpoint. Multiply the resulting bounds for the independent pairs and optimize in $t$. Take a net of mesh $\xi/(8\sqrt q)$ on the sphere and mesh $\xi/8$ in the interval. The total size is $\exp(O_{\xi,B}(q\log q))$ by packing disjoint balls of half the mesh around a maximal separated set. The union bound tends to zero since $n$ exceeds every power of $q$. The Lipschitz bound $\sqrt q\norm{v-v'}+|b-b'|$ for each summand and its expectation proves \eqref{emp}.
\end{proof}

Our choice of $n$ satisfies Lemma~\ref{empirical}. For $L=L_s$ take $t=\sqrt{2L}$ and $b=t-1/t$, bounded in absolute value by a constant depending on $L_0$. By $x_+\le e^{tx}/(et)$ and \eqref{mgf},
\[
 \E(Y_1-b)_+\le \frac{e^{t^2/2-tb}}{et}=\frac{e^{-L}}{t}.
\]
For any $s$ selected signed vectors choose $v$ along their sum if nonzero. Then
\[
 \frac{\sqrt q}{s}\norm{Z_s}
 \le b+\frac1s\sum_{i=1}^n(Y_i-b)_+
 \le t+e^{L_0}\xi\le\sqrt{2L/(1-\eps)}
\]
by choosing $\xi$ sufficiently small in terms of $\eps,L_0$. This is exactly sufficient by \eqref{two}. Thus all tests hold simultaneously, and Lemma~\ref{star} gives $N\ge n$. Letting $\eps\to0^+$ proves the joint limit.

Taking logarithms gives the asserted rates for finite $c$, using $\log(1+x)\sim x$ at zero. To obtain the supremum choose $a=d^{-2}$ for the lower bound. For the upper bound, sequences with $a\to0$ satisfy $\log N\le(1+o(1))d/2$ by $\log(1+x)\le x$. When $a$ stays bounded below, the two-sink test gives $\ip{e_i}{e_j}\le2^{2p-1}-1$, but a polynomial bound uniform even near $p=1/2$ follows directly from \eqref{cap} with $h=d^{-1/2}$: $\tau$ stays bounded below, so $N^{2a}=O(d)$. These alternatives exhaust subsequences and prove Theorem~\ref{joint}.

\section*{Reproducibility and formalization}
The proofs are analytic. The paper-specific Lean 4 directory is \href{https://github.com/alizeisnotalice/PTZ-Lean/tree/main/Papers/branching-degrees-in-the-gilbert-steiner-problem}{PTZ-Lean}.

\section*{Use of generative AI and author responsibility}
OpenAI Codex assisted with the mathematical analysis, the development of the proofs, literature checks, drafting and typesetting. OpenAI ChatGPT assisted with the editorial revision. The authors take full responsibility for the content of this paper.


\begin{thebibliography}{9}
\bibitem{C} D. Cherkashin, \emph{On branching points in the Gilbert--Steiner problem}, \href{https://arxiv.org/abs/2507.13532}{arXiv:2507.13532} (2025).
\bibitem{CP} D. Cherkashin and F. Petrov, \emph{Branching points in the planar Gilbert--Steiner problem have degree 3}, Pure Appl. Funct. Anal. \textbf{10} (2025), 331--338.
\bibitem{Gilbert} E. N. Gilbert, \emph{Minimum cost communication networks}, Bell System Tech. J. \textbf{46} (1967), 2209--2227.
\bibitem{T} Y. Teplitskaya, \emph{Open problems from the Length Optimization event at MDS 2026}, \href{https://arxiv.org/abs/2611.03403}{arXiv:2611.03403} (2026).
\bibitem{V} M. G. Volz, M. Brazil, C. J. Ras, K. J. Swanepoel and D. A. Thomas, \emph{The Gilbert arborescence problem}, Networks \textbf{61} (2013), 238--247.
\end{thebibliography}
\end{document}